\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=0.95in]{geometry}
\usepackage{titling}
\posttitle{\par\end{center}\vskip 0.2em}
\predate{}
\postdate{}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,pdftitle={Subexponential-Time Algorithms for Edge Coloring and Total Coloring},pdfauthor={Or Zamir}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Ostar}{O^*}
\newcommand{\problem}[1]{\textup{\textsc{#1}}}
\title{Subexponential-Time Algorithms for\\Edge Coloring and Total Coloring}
\author{A note by Or Zamir (Tel Aviv University)\\[2pt]{\normalsize\itshape Written with ChatGPT}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We show that both \problem{List Edge Coloring} and \problem{List Total Coloring} can be solved in deterministic $O^*(2^{o(m)})$ time and polynomial space, where $m$ is the number of edges in the input graph. In particular, this answers the long-standing question of whether \problem{Edge Coloring} on simple graphs can be solved in $2^{o(n^2)}$ time, where $n$ is the number of vertices. We obtain the algorithms by simple reductions to bounded-width \problem{Set Cover}, which was recently shown to admit subexponential-time algorithms by Chen, Mao and Zhang~\cite{CMZ26} and Koana, Kumabe and Nederlof~\cite{KKN26}.
\end{abstract}

\begin{quote}
\small
\noindent\rule{\linewidth}{0.3pt}\par\vspace{3pt}
\noindent\textbf{About this note.} The results presented in this note follow from a combination of simple and known reductions, developed and organized with the assistance of OpenAI's ChatGPT 6. The writing itself is also heavily AI-assisted, and the author's contributions were primarily in directing the work, copy-editing for clarity, and inserting the appropriate attributions. This note is not intended for publication.
\end{quote}

\section{Introduction}
In the \problem{Edge Coloring} problem we are given a graph $G=(V,E)$ and are asked to find the smallest number of colors with which one can color the edges of $G$ so that no two incident edges are of the same color. This problem is NP-hard even when restricted to cubic graphs \cite{Hol81}. The generalization of the problem to \problem{List Edge Coloring} asks whether there exists such a coloring where every edge $e\in E$ receives a color from a given list $L(e)$.

Denote by $n$ and $m$ the number of vertices and edges in $G$, respectively. In contrast to many other NP-hard graph problems, for a long time it was not known whether \problem{Edge Coloring} can be solved in $2^{o(n^2)}$ time (see, e.g., \cite{KS18,KM24}). Applying the general algorithm for vertex coloring of Bj\"orklund, Husfeldt and Koivisto \cite{BHK09} to the line graph of $G$ yields a running time of $\Ostar(2^m)$. Kowalik and Soca\l a \cite{KS18} extended this bound to \problem{List Edge Coloring} and showed that the latter problem cannot be solved in $2^{o(n^2)}$ time unless the Exponential Time Hypothesis is false. Recently, Akmal and Koana \cite{AK25} improved the running time of both problems on connected graphs to $\Ostar(2^{m-3n/5})$, with one-sided error and using only polynomial space, and asked whether \problem{Edge Coloring} can be solved in $\Ostar(1.9999^m)$ time. Throughout this note, $\Ostar(\cdot)$ hides factors polynomial in the explicit input size.

We also consider \problem{Total Coloring}, the problem of coloring both the vertices and the edges of $G$ so that adjacent vertices, incident edges, and an edge and either of its endpoints, receive distinct colors. Computing the minimum number of colors needed for a total coloring is NP-hard \cite{SA89}. In \problem{List Total Coloring} a list of permissible colors is given for each vertex and each edge.

\begin{theorem}\label{thm:main}
There are deterministic algorithms using polynomial space for \problem{List Edge Coloring} and \problem{List Total Coloring}, with running times
\[
  \Ostar\!\left(2^{O(m\log\log m/(\log m)^{1/4})}\right)
  \quad\text{and}\quad
  \Ostar\!\left(2^{O(m\log\log m/(\log m)^{1/6})}\right),
\]
respectively. In particular, both the chromatic index and the total chromatic number of a graph can be computed in $\Ostar(2^{o(m)})$ time and polynomial space.
\end{theorem}
Our algorithms work for loopless multigraphs as well. Following the recent refutations of the Exponential Time Hypothesis~\cite{Ant26,Ope26}, Chen, Mao and Zhang~\cite{CMZ26} and Koana, Kumabe and Nederlof~\cite{KKN26} obtained subexponential-time algorithms for bounded-width \problem{Set Cover}. We use the following theorem of Koana et al.~\cite[Theorem~1.1]{KKN26} as a black box.

\begin{theorem}[{\cite{KKN26}}]\label{thm:sc}
Given an $N$-element universe and a family of its subsets of size at most $d$, the minimum size of a set cover can be computed in deterministic $\Ostar(2^{O(\varepsilon\log(1/\varepsilon)N)})$ time and polynomial space, where $\varepsilon=d/\sqrt{\log N}\leq 1/3$.
\end{theorem}
The bound is uniform in $d$, which need not be constant. All logarithms in this note are to base two.

\section{A reduction to Set Cover}
We first show how to use Theorem~\ref{thm:sc} as a black box to decide whether one can choose pairwise disjoint representatives from a collection of families of sets, where all sets within each family have the same size. If the sets are of bounded size, we obtain an algorithm running in time subexponential in the total size of the chosen sets, up to a polynomial factor in the input size. We combine standard reductions between packing and covering problems (see also \cite{EFMR24}) with the color-coding approach~\cite{AYZ95} to set packing of Koutis~\cite{Kou05}.

Let $\mathcal F_1,\ldots,\mathcal F_p$ be families of sets, and let $U$ be the union of all the input sets. All members of $\mathcal F_i$ are of the same size $k_i\geq 1$. Denote $K=\sum_{i=1}^p k_i$ and $d=\max_i k_i$. If a family is empty or $|U|<K$, there can be no such representatives. We may assume $K\geq 4$, as bounded values of $K$ can be handled by exhaustive search.

Assume first that we are given a function $h:U\to [R]$, for some $R\geq K$. Discard every set on which $h$ is not injective. We construct an instance of \problem{Set Cover} on the universe
\[
  [R]\ \dot\cup\ \{x_1,\ldots,x_p\}\ \dot\cup\ \{y_1,\ldots,y_{R-K}\}.
\]
For every remaining $S\in\mathcal F_i$ we add the set $\{x_i\}\cup h(S)$. For every $j\in[R]$ and $1\leq \ell\leq R-K$ we add the set $\{j,y_\ell\}$. We ask whether the universe can be covered by $p+R-K$ sets.

As every set in our instance contains exactly one element outside of $[R]$, any cover of size at most $p+R-K$ must consist of one set containing each $x_i$ and one set containing each $y_\ell$. The former sets cover at most $K$ elements of $[R]$ (counting multiplicities) and the latter at most $R-K$. Thus the images of the sets chosen from the $\mathcal F_i$ must be pairwise disjoint. In particular, the original sets are pairwise disjoint. Conversely, if there are pairwise disjoint sets $S_i\in\mathcal F_i$ such that $h$ is injective on their union, we obtain a cover of the desired size by choosing the corresponding sets and covering the remaining $R-K$ elements of $[R]$ using the $y_\ell$.

By hashing into a slightly larger universe we can significantly reduce the probability of collisions, while still solving the resulting instance in subexponential time. For a uniformly random function into $[R]$, where $R=CsK$ for a constant $C\geq 1$ and $s\geq 2$, the probability of being injective on a fixed $K$-element set is at least $2^{-O(K/s)}$ (see also \cite{AG07}). For the deterministic algorithm we use the standard two-level hashing scheme of Fredman, Koml\'os and Szemer\'edi~\cite{FKS84} together with the perfect hash families of Naor, Schulman and Srinivasan~\cite{NSS95}. We include the short argument to make the enumeration time and space bounds explicit.

\begin{lemma}\label{lem:hash}
Let $|U|\geq K\geq 4$ and $2\leq s\leq \log K$. We can deterministically enumerate a family of functions from $U$ into universes of size between $K$ and $O(Ks)$ in time $2^{O(K\log\log K/s)}\poly(|U|)$ and polynomial space, such that every $K$-element subset of $U$ is mapped injectively by some function.
\end{lemma}
\begin{proof}
By \cite[Lemma~2 and Theorem~3(iv)]{NSS95}, we can construct in polynomial time a family of $t^{O(1)}\log M$ functions from a universe of size $M\geq t\geq 2$ to $[t^2]$ such that every $t$-element subset is mapped injectively by some function. Using this with $t=K$, we enumerate an initial hash into $[K^2]$ at a polynomial cost, and work on this reduced universe. We then enumerate a polynomial-size universal hash family~\cite{CW79} into $B=\lceil K/s\rceil$ buckets. For any $K$-element set, the expected sum of squared bucket loads is $K+O(K^2/B)=O(Ks)$. We enumerate all load profiles $(t_1,\ldots,t_B)$ with $\sum_i t_i=K$ and $\sum_i t_i^2\leq C_0Ks$ for a sufficiently large constant $C_0$. There are at most $\binom{K+B-1}{B-1}=2^{O(B\log s)}$ profiles before filtering. For each profile we enumerate, independently for each bucket $i$, the above perfect hash family on $[K^2]$ with $t=t_i$, restricting its functions to the bucket, using a constant function if $t_i\leq 1$ and disjoint ranges for different buckets. The total range size is $\sum_i\max\{1,t_i^2\}=O(Ks)$ and is at least $K$. Some composition is injective on the desired set. The product of the local family sizes is at most $2^{O(\sum_i\log(t_i+1)+B\log\log K)}=2^{O(B\log\log K)}$, by concavity of the logarithm and $s\leq\log K$. All local families have polynomial size and can be constructed in polynomial time; their Cartesian product is enumerated one function at a time.
\end{proof}

The \problem{Set Cover} instance above has $O(Ks)$ elements and sets of size at most $d+1$. Its explicit size, including the $O(R^2)$ additional sets, is polynomial in the original input size. Combining Theorem~\ref{thm:sc} and Lemma~\ref{lem:hash}, we can therefore choose pairwise disjoint representatives from the $\mathcal F_i$, if such exist, in time
\begin{equation}\label{eq:runtime}
 \Ostar\!\left(2^{O(K\log\log K(1/s+ds/\sqrt{\log K}))}\right),
\end{equation}
provided $2\leq s\leq \log K$, $d+1\leq \sqrt{\log K}/3$ and $K$ is sufficiently large. Indeed, the number $N$ of elements of the instance satisfies $K\leq N\leq O(Ks)$ and thus $\log N=\Theta(\log K)$. Each instance is solved and discarded before proceeding to the next one, so we use polynomial space. Setting $s=\lceil(\log K)^{1/4}/\sqrt d\rceil$ balances the two terms in the exponent and gives
\begin{equation}\label{eq:balanced}
 \Ostar\!\left(2^{O\left(K\sqrt d\log\log K/(\log K)^{1/4}\right)}\right).
\end{equation}
We apply this reduction twice below, handling the finitely many small input graph sizes by exhaustive search over the lists.

\section{List Edge Coloring}
For every edge $e=uv\in E$ let
\[
  \mathcal F_e=\big\{\{(u,c),(v,c)\}: c\in L(e)\big\}.
\]
There is a proper list edge coloring if and only if we can choose pairwise disjoint representatives from these $m$ families. Indeed, sets from two distinct families intersect if and only if the corresponding edges are incident and are assigned the same color. This is also the usual reduction to a full rainbow matching (see, e.g., \cite[Section~5.1]{Wdo26}). Here $d=2$ and $K=2m$. The running time in \eqref{eq:balanced} gives the first bound in Theorem~\ref{thm:main}.

\section{List Total Coloring}
Assume without loss of generality that $G$ has no isolated vertices (we only need to check that their lists are nonempty). In particular, $n\leq 2m$. Let $D\geq 3$ be a parameter to be chosen later. We first remove from consideration every vertex $v$ with $|L(v)|>2\deg_G(v)$. We will color these vertices greedily at the end: at most $2\deg_G(v)$ colors are forbidden for $v$ by the vertices adjacent to it and the edges incident to it. We keep all the edges of $G$.

Let $H$ be the set of vertices still to be colored that have degree greater than $D$. We guess the color of every vertex in $H$. As we did not remove these vertices in the previous step, the number of guesses is at most
\[
 \prod_{v\in H}|L(v)|\leq\prod_{v\in H}2\deg_G(v)
 \leq 2^{\sum_{v\in H}\deg_G(v)\log(2D)/D}
 \leq 2^{2m\log(2D)/D}.
\]
In the second inequality we used that $\log(2x)/x$ is decreasing for $x\geq 3$. We discard guesses that give the same color to adjacent vertices in $H$, and remove each guessed color from the lists of the appropriate adjacent vertices and incident edges.

Denote by $A$ the set of vertices still to be colored (excluding the vertices we postponed to the end). Each of them has degree at most $D$. We again form one family $\mathcal F_e$ for each edge $e=uv\in E$, exactly as in the previous section, and additionally form one family for each $v\in A$:
\[
 \mathcal F_v=\big\{\{(v,c)\}\cup\{(e,c):e\in E(G[A]),\ v\in e\}: c\in L(v)\big\}.
\]
We use the updated lists and treat pairs $(v,c)$ and $(e,c)$ as elements of disjoint universes. As before, an assignment of colors to the remaining objects is valid if and only if the corresponding sets are pairwise disjoint: the vertex--color pairs encode conflicts between incident edges and between a vertex and an incident edge, and the edge--color pairs encode conflicts between adjacent vertices of $A$.

The important point is that although the sets of $\mathcal F_v$ may be larger than two, their \emph{total} size in a solution is still linear in $m$. In the notation of Section~2 we have
\[
  d\leq D+1,\qquad 2m\leq K=2m+|A|+2|E(G[A])|\leq 6m.
\]
We can thus set $D=\max\{3,\lceil(\log m)^{1/6}\rceil\}$. Both the running time in \eqref{eq:balanced} and the number of guesses for $H$ are at most $\Ostar(2^{O(m\log\log m/(\log m)^{1/6})})$. Combining the algorithms gives the claimed running time.

In both problems a coloring can be recovered by standard self-reduction, restricting lists to individual colors and invoking the decision algorithm a polynomial number of times. The unrestricted optimization problems can be solved by binary search on the size of a common list of colors. After handling isolated vertices, at most $3m$ colors are ever needed (the case $m=0$ is trivial). This completes the proof of Theorem~\ref{thm:main}.

\end{document}